\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{xcolor,tikz,listings}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{xurl}
\definecolor{ink}{HTML}{16394C}
\definecolor{ocean}{HTML}{036B76}
\definecolor{rust}{HTML}{983E1E}
\definecolor{slate}{HTML}{495766}
\usepackage[pdfencoding=auto,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ocean]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Ce Shen},pdftitle={Reusing RustCrypto ML-KEM Proofs Across Compiler Builds with lean-ml-kem-ntt},
  pdfkeywords={Lean 4, functional correctness, ML-KEM, instruction semantics, serialization}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\githome}{https://github.com/shencebebetterme}
\tikzset{box/.style={draw=ink,rounded corners=1pt,fill=ink!3,align=center,
  inner sep=5pt,font=\small},arr/.style={-{Stealth[length=4.4pt]},semithick,ink}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\@setauthors}{%
  \begingroup\centering\normalfont
  \vskip 1em
  {\small\scshape\authors\par}\vskip .35em
  \footnotesize
  \def\address##1##2{##2\par}%
  \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}%
  \addresses
  \endgroup
  \global\let\addresses\@empty}
\makeatother
\title[Proof reuse with lean-ml-kem-ntt]{Reusing RustCrypto ML-KEM Proofs\\Across Compiler Builds with \texttt{lean-ml-kem-ntt}}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 30, 2026}
\newcommand{\src}[2]{\href{\githome/lean-ml-kem-ntt/blob/738b058da222fd13c5f7d97b96f6639873cb8931/MlKem/#1.lean}{\code{#2}}}
\newcommand{\vsrc}[2]{\href{\githome/lean-ml-kem-ntt/blob/738b058da222fd13c5f7d97b96f6639873cb8931/vendor/lean-crypto-tactics/CryptoAutomation/#1.lean}{\code{#2}}}
\newcommand{\ntt}{\operatorname{NTT}}
\newcommand{\intt}{\operatorname{INTT}}
\newcommand{\eval}{\operatorname{Eval}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\enc}{\operatorname{Enc}}
\newcommand{\F}{\mathbb F}

\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Acc}{\operatorname{Acc}}

\begin{document}
\begin{abstract}
A change of Rust compiler preserved the selected arithmetic instructions
of a RustCrypto ML-KEM build but replaced nine public-key packing loops.
We present \texttt{lean-ml-kem-ntt}, a Lean 4 library whose client
proofs retain the same coefficient specification across the change. The first result identifies the output of five modeled
arithmetic intervals with schoolbook multiplication modulo $X^{256}+1$
for every input pair over $\mathbb F_{3329}$. A second result connects
a post-sampling client to public bytes for ranks two through four.
The compiler comparison couples one vector iteration to two scalar
iterations, including their exit tests and failure on exhausted fuel.
We prove a converse for the public format. Equality of the modeled
outputs for two valid calls is equivalent to equality of their canonical
public rows and suffix. Both Rust builds and both Lean client models
match the 88,800 public bytes of 75 published test cases. The proofs
use restricted instruction semantics and local call contracts. Source
selection, ELF correspondence, sampling and execution of the complete
binaries remain outside the kernel proof.
\end{abstract}
\maketitle

\section{A change at the last loop}
With Rust 1.94.0, a selected packing loop in a locked build of the
RustCrypto \texttt{ml-kem} crate reads four 16-bit words and emits six
bytes. With Rust 1.95.0, the corresponding loop reads eight words and
emits twelve bytes. The new code uses vector shifts, a mask and a set
of lane extractions. Even the pointer setup has moved. Checking for the
old function layout now fails before any polynomial arithmetic is compared.

The observable required here is precise. Given the public rows in the
implementation's representation, the output must contain the prescribed
bytes in order. For a compiler change, there are two useful levels of
generality. On an arbitrary input image we can prove equality of the
two packing programs. On canonical input rows we can also prove that
the bytes determine the rows and the suffix. At the arithmetic end of
the pipeline, a related distinction appears. Two signed intermediate
words may differ while representing the same residue. A test insisting
on identical words after every stage would reject some correct executions.

This paper describes \href{\githome/lean-ml-kem-ntt/tree/738b058da222fd13c5f7d97b96f6639873cb8931}{\texttt{lean-ml-kem-ntt}},
a Lean 4~\cite{lean}
library for the functional correctness of selected RustCrypto
operations~\cite{crate}. It relates a coefficient model of the operations
in FIPS 203~\cite{fips} to machine-word functions, selected Rust source
expressions, and programs decoded from instruction records. The development
uses the symbolic execution and checking utilities of a pinned
\texttt{lean-crypto-tactics} snapshot. Figure~\ref{fig:map} separates
these levels. The compiler comparison is a case study of how much of a
proof survives a change of code shape.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small]
\node[box,text width=3.05cm] (coeff) at (0,0) {Signed convolution\\and direct evaluation};
\node[box,text width=3.05cm] (word) at (4.55,0) {Word arithmetic\\and lane layouts};
\node[box,text width=3.05cm] (src) at (9.1,0) {Portable and SIMD\\source expressions};
\node[box,text width=3.05cm] (srcraw) at (9.1,1.6) {Pinned Rust crates};
\node[box,text width=3.05cm] (raw) at (9.1,-3.3) {Archive and linked\\ELF intervals};
\node[box,text width=3.05cm] (core) at (9.1,-1.65) {Decoded arithmetic\\and local calls};
\node[box,text width=3.05cm] (client) at (4.55,-1.65) {Post-sampling rows\\and packing loops};
\node[box,text width=3.05cm] (bytes) at (0,-1.65) {Canonical public\\bytes and suffix};
\draw[arr] (word)--(coeff);
\draw[arr] (src)--(word);
\draw[arr] (core)--(src);
\draw[arr] (client)--(core);
\draw[arr] (client)--(bytes);
\draw[arr] (bytes)--(coeff);
\draw[arr,dashed,rust] (srcraw)--(src);
\draw[arr,dashed,rust] (raw)--(core);
\draw[arr] (-1.4,1.68)--++(.85,0) node[right] {Lean proof dependency};
\draw[arr,dashed,rust] (-1.4,1.04)--++(.85,0) node[right,ink] {External correspondence check};
\node[align=center,font=\footnotesize,ink] at (2.27,-3.3)
  {Input images may differ in padding.\\
   Public rows and the suffix fix every output byte.};
\end{tikzpicture}
\caption{Proof dependencies and external checks. The arrows summarize
how results are used. They do not describe a verified compilation pass.}
\label{fig:map}
\end{figure}

The development offers three reusable proof boundaries. First, the
polynomial product has a specification independent of the transform.
Second, symbolic lane programs have word-level postconditions independent
of the internal register schedule. Third, a local equivalence between
packing loops allows the new client theorem to be proved by rewriting
the old one. The accompanying file \code{anc/Serialization.lean} proves
the public-format converse for calls with potentially different memory
contexts and extends the single-pair format argument to complete records.

\section{A specification independent of the program}\label{sec:spec}
Fix $q=3329$, $\F=\Z/q\Z$ and $R=\F[X]/(X^{256}+1)$. In Lean,
\code{Poly} is a length-256 vector of values in \code{Fin 3329}.
The specification of a product $a\star b$ is the following vector.
\begin{equation}\label{eq:school}
 (a\star b)_i=\sum_{j=0}^{i}a_j b_{i-j}
              -\sum_{j=i+1}^{255}a_j b_{256+i-j},
 \qquad 0\le i<256 .
\end{equation}
The second sum is empty at $i=255$. Multiplication of $X^{255}$ by $X$
yields the constant $-1$, a useful check of the sign at wraparound.
The equality \src{Product}{schoolbook_coeff} follows from repeated
multiplication by $X$ with that sign rule. A round trip through a transform
and its inverse would not suffice to establish~\eqref{eq:school}. For
example, permuting output coordinates and undoing that permutation in the
inverse leaves the round trip intact, while the intervening multiplication
may attach constants to the wrong coordinates.

\subsection{Identifying the coordinates}
Write $\rev_7(i)$ for bit reversal on seven bits and
$\gamma_i=17^{2\rev_7(i)+1}$ in $\F$ for $0\le i<128$. The independent
evaluation formula assigns two field elements to each $i$.
\begin{equation}\label{eq:evaluation}
 \eval(a)_{2i+d}=\sum_{j=0}^{127}a_{2j+d}\gamma_i^j,\qquad d=0,1 .
\end{equation}
The theorem \src{Evaluation}{ntt_component} proves that the fixed
butterfly schedule computes precisely~\eqref{eq:evaluation}. To see the
invariant, keep the target $i$ fixed and let $h$ be the current number
of pairs in its block. Evaluate just the parity-$d$ coefficients of
that block, starting the exponent at zero. Splitting into two halves
expresses the evaluation as the first half plus $\gamma_i^{h/2}$ times
the second. The signed twiddle for the child containing $i$ is this
factor. One butterfly layer therefore preserves the projected value
while halving $h$. At $h=128$ the projection is~\eqref{eq:evaluation}.
At $h=1$ it is a single output cell. The table identities involve
finite public indices, with the input coefficients left symbolic.

\begin{proposition}[Product correspondence]\label{prop:product}
Use $\circ_i$ for multiplication in the quotient ring $\F[X]/(X^2-\gamma_i)$.
Then the $i$th pair of $\eval(a\star b)$ is the product under $\circ_i$
of the $i$th pairs of $\eval(a)$ and $\eval(b)$.
\end{proposition}
\begin{proof}
The pair $(u,v)$ represents $u+vX$. Multiplication by $X$ carries it
to $(\gamma_i v,u)$. Because $\gamma_i^{128}=-1$, this rule is
consistent with the negative wrap of the last coefficient. Applying
the rule twice multiplies both coordinates by $\gamma_i$. Expanding
$a\star b$ as a sum of scaled shifts of $b$ now separates the even and
odd powers of $a$. For pairs $(u,v)$ and $(w,z)$ the result is
$(uw+\gamma_i vz,uz+vw)$.
\end{proof}

The proof of \src{Product}{ntt_schoolbook} uses an induction over
partial products. The two transform round trips then give the product
theorem. Linearity yields \src{Dot}{ntt_dot} for any list of products,
so a sum in the transform domain needs just one inverse at the end.
The length restriction that appears below enters through the bounded
word implementation.

\section{From residues to signed words}\label{sec:words}
For a signed 16-bit word $v$ let $[v]$ be its integer value. The relation
used throughout \src{Machine/Butterfly}{Rep} has two conjuncts,
\[
 \Rep_H(v,a)\quad\Longleftrightarrow\quad
       \abs{[v]}<H\quad\text{and}\quad [v]\equiv a\pmod q .
\]
The first justifies arithmetic operations in the intended signed range.
The second is the quantity consumed by the next field argument. At the
input, canonical coefficients have $H=q$. In the forward transform,
multiplication by a prepared constant returns a representative of
magnitude below $q$. Addition and subtraction can increase the bound
by $q$ per layer. The invariant of \src{Machine/Transform}{lazy_bound}
after $j$ layers is $(1+j)q$, at most $26\,632$ for all seven layers.
A final reduction and sign correction return canonical words.

The inverse uses a separate schedule of reductions. In a recorded
third inverse stage, the vector path retains $-456-1230=-1686$ at
coefficient 37, while the portable path stores $1643$. The difference
is $-3329$. On this input 61 positions differ at that stage.
\src{Source/Trace}{inverseTrace_difference} proves divisibility by
$3329$ for the signed difference at each aligned position.
\src{Source/Trace}{inverseTrace_coefficient} supplies the range and
the field interpretation at the physical position of a logical
coefficient. The differential test compares each implementation to
its own word model, then compares residues across the two paths.

\subsection{Prepared products}
For a sum of terms let $m$ count individual signed products in one
32-bit accumulator. Preparing the right operand introduces a scale
factor $2^{16}$. The relevant invariant is
\begin{equation}\label{eq:acc}
 \Acc_m(v,a)\quad\Longleftrightarrow\quad
 \abs{[v]}\le m\cdot3328^2,\qquad [v]\equiv 2^{16}a\pmod q .
\end{equation}
Here $[v]$ uses signed 32-bit interpretation. Each output coordinate of
the pair product in Proposition~\ref{prop:product} receives two signed
products per term, with the factor $\gamma_i$ already incorporated
where required. Four terms give $m\le8$. The resulting integer bound
$8\cdot3328^2=88\,604\,672$ is sufficient both for additions and for
the precondition of wide reduction. The lemmas
\src{Machine/Accumulator}{acc_add_fits},
\src{Machine/Accumulator}{acc_admissible} and
\src{Machine/Accumulator}{finish_correct} separate these obligations.
The bound is sufficient for the supported ranks. It does not assert
that the next term overflows.

\section{Relating the executable models}\label{sec:object}

\subsection{Source expressions}
The two input archives are
\texttt{module-lattice} 0.2.7 and \texttt{ml-kem} 0.3.8. The extractor checks
their digests, selects bodies and specializes a small grammar.
For instance, lane-width parameters are instantiated and the bodies of
the high-half multiply and wrapping operations are retained. A fixed
coordinate of a prepared multiply-add is projected out of its enclosing
loop. The SIMD quotations retain immediate selectors, the short sequence
of shuffle calls, stage counters and the inverse midpoint.

These choices are consequential. Narrowing preserves low bits, signed
extension replicates the sign, and multiplication in a fixed-width
release expression may wrap. The theorem
\src{Source/Refinement}{barrett_eq} compares the quoted reduction with
the word model on every 16-bit argument. The source refinement then
identifies the portable and SIMD products with~\eqref{eq:school}.
Extraction is external. The proof neither parses arbitrary Rust nor
validates the source-to-quotation translation for arbitrary programs.

\subsection{Symbolic execution of the transform cores}
Register allocation and instruction interleaving differ from a
source-level sequence of layers. The object proof uses symbolic names
for logical coefficients after a transform prefix. Machine locations
hold terms in those names. A local rewrite may identify an expression
with the output cell of a known operation. This permits a physical
register to hold different logical positions over time, without assuming
that all the cells of a layer exist simultaneously as registers.

For clarity, consider a file of vector slots $F$, a sequence $P$ of
writes and an interpretation $I$ of symbolic terms as concrete words.
The simulation argument has the following form for a checked output
location $\ell$.
\[
  I\big(\operatorname{run}_{\rm sym}(P,F)(\ell)\big)
   =\operatorname{run}_{\rm word}(P,I\circ F)(\ell).
\]
The induction on writes uses the local rule correctness theorems.
A practical complication is repeated lookup of a term through a chain
of earlier writes. The vendored module \vsrc{Replay}{Replay.read_execute}
justifies a cached evaluator against the functional model. The read of
a newly written slot is computed from cached lanes, and an unrelated
slot retains its earlier meaning. This permits kernel evaluation of the
finite control and location checks with symbolic input coefficients.

One rule in \src{Object/Rules}{shift_scale} treats a compiled inverse
scaling operation. In 16-bit word notation it has the form
\[
 \operatorname{ashr}(x,7) -
   \operatorname{mulHi}(x\mathbin{\ll}9,3329)
   =\operatorname{mulConst}(x,\mathrm{invScale}).
\]
Here the left shift keeps the low 16 bits and the high-half multiplication
is signed. The proof relates the arithmetic shift to the high half of
the product by 512. The equality covers the entire word domain. The
rule \src{Object/Rules}{add_negative} similarly handles addition of a
product by the word representing $-3329$ in a reduction.

\src{Object/Certificate}{checked} divides the 256 observable cells into
two parity classes in each direction, making four closed computations.
After successful decoding the symbolic result for each cell is the
name of its expected final coordinate. The local simulation theorem
interprets that result. \src{Object/Refinement}{core_correct} is
quantified over the initial lanes and the other scratch slots.
Thus enumeration is over positions and instruction structure, nowhere
over $3329^{256}$ possible input vectors.

\begin{table}[tb]
\centering\small
\caption{Selected archive regions in each build. The last column counts
vector writes after expansion of one invocation. For accumulation $l$
is the number of input pairs. Static counts include scalar instructions.}
\label{tab:archive}
\begin{tabular}{@{}lrrr@{}}
\toprule
Region & Bytes & Instructions & Vector writes\\
\midrule
Forward transform &2,316&422&652\\
Inverse transform &2,785&504&734\\
Sign correction &1,998&293&290\\
Preparation &214&37&220\\
Accumulation &731&107&$33+256l+226$\\
\midrule
Product subtotal &8,044&1,363&\\
Addition &989&161&161\\
Call entry and exit regions &190&52&\\
\midrule
Selected archive total &9,223&1,576&\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Five regions for one product}
Table~\ref{tab:archive} counts code once even when the result uses the
same function twice. Preparation splits the right input into three
streams of 128 words, the even and odd components and the additional
root-scaled component. The object invariant for the multiply-add loop
identifies a zero register and two arrays of 128 dwords with the two
running components. The update is checked on symbolic accumulator values.
\src{Object/Mac}{step_inv} proves one iteration,
\src{Object/Mac}{fold_inv} lifts it to a list, and
\src{Object/Mac}{correct} relates the completed word program to the
source model. Equation~\eqref{eq:acc} supplies the separate field
argument when the inputs are canonical and the list has at most four
pairs.

In the namespace \code{MlKem.Object}, the central theorem reduces to
substitution of three program correspondences and the source result.
\begin{lstlisting}
theorem product_correct (a b : Poly) :
    inverse (multiply (forward (load a)) (forward (load b))) =
      load (schoolbook a b) := by
  rw [inverse_eq, multiply_eq, forward_eq, forward_eq,
      Source.Simd.product_correct]
\end{lstlisting}
The functions on the left use decoded records, including sign correction
after the cores. The right side is the canonical loading of the vector
in~\eqref{eq:school}. \src{Object/Refinement}{dot_correct} gives the
corresponding sum-of-products result.

\subsection{Memory assumptions}\label{sec:memory}
Identifying the final vector register file does not identify the caller's
returned bytes. \src{Object/Frame}{correct} follows a restricted model
of the two 512-byte copies, the core, sign correction and return for
each transform. Its precondition requires two disjoint buffers outside
the reserved stack interval, sufficient stack space and representable
64-bit addresses. The destination contains the returned words. The
postcondition also specifies the three saved registers, original return
address, updated stack pointer, destination pointer and unchanged bytes
outside the destination and reserved stack. The effect of a nonoverlapping
\texttt{memcpy} and the relevant calling convention are assumptions.

A different interface occurs in \src{Object/Window}{dot_correct}.
Two disjoint byte slices hold ordinary and prepared rows. Their strides
are 512 and 768 bytes respectively. The initial index can be nonzero.
The cursor proof relates each byte-addressed read to a list element and
the advance to the next pair. Arbitrary bytes outside the slices are
permitted. A single-term test never observes how the pointers advance
to a second term, so the test suite also exercises longer lists.
The call and cursor contracts compose through Lean values. They do not
specify a single address space for the whole executable.

\section{A public byte specification}\label{sec:client}
The matrix in the public-key computation is sampled in the transform
domain. To describe the computation after sampling, fix $k\in\{2,3,4\}$,
a $k$-by-$k$ array $\widehat A$ of transformed rows, coefficient vectors
$s,e\in R^k$ and $\rho$ of length 32 bytes. Define canonical public rows
by
\begin{equation}\label{eq:key}
 U_i=\eval\left(\left(\sum_{j=0}^{k-1}
       \intt(\widehat A_{ij})\star s_j\right)+e_i\right).
\end{equation}
The error row $e_i$ is added once, after summation. The use of $\intt$ is
on the specification side. The executable model consumes $\widehat A$
directly. \src{PublicKey}{operands_eq} uses $\ntt(\intt(A))=A$ to bridge
the domains for arbitrary $A$. In particular the theorem requires no
relation between $\widehat A$ and $\rho$.

For two consecutive canonical entries $x,y\in\{0,\dots,3328\}$ put
\begin{equation}\label{eq:digits}
 D(x,y)=\left(x\bmod256,\;
          \lfloor x/256\rfloor+16(y\bmod16),\;
          \lfloor y/16\rfloor\right).
\end{equation}
Concatenating these triples gives $\enc(U_i)$ of length 384. The
specification $\mathcal B$ is the concatenation of these encodings in row
order followed by $\rho$. The executable client runs $2k$ forward calls,
forms each row by the byte-addressed product iterator, adds the transformed
error row and performs sign correction. It reads the encoded rows and
suffix from an image with fixed observed offsets and arbitrary remaining
bytes. The two compiler builds share this path through the computation
of the public rows.

\begin{theorem}[Post-sampling client]\label{thm:client}
For every typed input of rank $2\le k\le4$ and every context satisfying
the forward-call and iterator contracts, each modeled client returns
success and the byte sequence $\mathcal B$ of length $384k+32$.
\end{theorem}
\begin{proof}
The forward-call contract supplies the transform of the two vectors.
For each row, the iterator refinement and~\eqref{eq:acc} give the
sum of pair products. Linearity and Proposition~\ref{prop:product}
give~\eqref{eq:key}. The scalar packing proof converts the shifted
word stores to~\eqref{eq:digits} and establishes the length of every
row. The suffix copy reads the final 32 prescribed bytes. This gives
\src{Object/Client}{Client.publicBytes_correct}. The calculation
in Section~\ref{sec:builds} replaces the scalar serializer with the
second serializer by equality on arbitrary images, yielding
\src{Object/Migration}{SsePack.publicBytes_correct}.
\end{proof}

\section{One vector iteration and two scalar iterations}\label{sec:builds}
The two builds share the Cargo manifest, dependency lockfile, release
profile, one code-generation unit and the target
\texttt{x86\_64-unknown-linux-gnu}. The older packing code uses a scalar
pointer six bytes beyond the start of its current group and addresses
earlier words by negative offsets. The new SSE2 code loads sixteen bytes
directly. Figure~\ref{fig:packing} shows the natural synchronization
point.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.24cm,y=.84cm,font=\small]
\foreach \i in {0,...,7} {
 \draw[ink,fill=ink!4] (\i,2) rectangle ++(1,.61);
 \node at (\i+.5,2.305) {$x_{\i}$}; }
\foreach \i in {0,...,3} {
 \pgfmathtruncatemacro{\aaidx}{3*\i}
 \pgfmathtruncatemacro{\bbidx}{3*\i+2}
 \draw[ocean,fill=ocean!7] (2*\i+.06,.65) rectangle ++(1.88,.67);
 \node at (2*\i+1,.98) {$b_{\aaidx}\ldots b_{\bbidx}$};
 \draw[arr] (2*\i+1,1.98)--(2*\i+1,1.36);}
\draw[decorate,decoration={brace,amplitude=5pt},thick,ink] (0,2.74)--(8,2.74)
 node[midway,above=6pt] {One 16-byte vector load at $s$};
\draw[decorate,decoration={brace,mirror,amplitude=5pt},rust] (0,.51)--(3.95,.51)
 node[midway,below=6pt] {Scalar pointer $s+6$};
\draw[decorate,decoration={brace,mirror,amplitude=5pt},rust] (4.05,.51)--(8,.51)
 node[midway,below=6pt] {Scalar pointer $s+14$};
\end{tikzpicture}
\caption{Local coupling of the packing programs. Each $x_i$ is a 16-bit
word and each $b_j$ a byte. Both paths advance the input by 16 bytes
and the output by 12 bytes at the next common boundary.}
\label{fig:packing}
\end{figure}

\subsection{Lane equality}
For arbitrary 16-bit words $x,y$, the target triple consists of the
low three bytes of $x\mathbin{\mathrm{OR}}(y\ll12)$. The scalar code
writes its low word and the low byte of $y\gg4$. In the vector code,
a dword starts as $(y\ll16)\mathbin{\mathrm{OR}}x$. Masking the low
half and shifting the high half down by 16 and back up by 12 computes
the same low 24 bits. After extraction of the first dword, three shuffles
supply the remaining low dwords for extraction. Only the low two selector
bits of each shuffle matter for the following store. The lemmas
\src{Object/SsePack}{lane_eq}, \src{Object/SsePack}{emit_eq} and
\src{Object/SsePack}{chunk_eq} establish equality with two scalar
chunks on the same image.

\subsection{Control flow}
Write $V(n,s,d)$ and $S(n,s,d)$ for the two loop executions with
iteration fuel $n$, source pointer $s$ and output counter $d$.
Each returns an optional byte sequence. For fixed rank and row the
invariant of \src{Object/SsePack}{loop_eq} is
\begin{equation}\label{eq:couple}
 V(n,s,12r)=S(2n,s+6,12r).
\end{equation}
At zero fuel both fail. In the inductive step the first scalar comparison
tests $12r+6=384$, which is impossible. The second comparison tests
$12r+12=384$, exactly the vector exit condition. By chunk equality the
outputs agree on termination. On continuation the sources become
$s+16$ and $s+22$, the counters become $12(r+1)$ and the remaining
fuel is again in a ratio of two. The induction hypothesis covers both
failure and success. The argument uses a common counter boundary and
does not assume that either loop runs to completion.

Instantiating~\eqref{eq:couple} for all $2+3+4=9$ row programs, then
sharing the suffix copy, gives the following theorem in
\code{MlKem.Object.SsePack}.
\begin{lstlisting}
theorem serialize_eq (m : Region) (hk : 2 $\le$ k) (h : k $\le$ 4) :
    serialize k m = Encoder.serialize k m
\end{lstlisting}
No condition on the high bits of the input words is used here. This
generality keeps the loop proof independent of the arithmetic proof.

\subsection{Changing the packer}\label{sec:plug}
In the library, \code{MlKem.Object.Migration} imports
\src{Object/Client}{Client} and \src{Object/SsePack}{SsePack}. These
branches meet at a shared type, \src{Object/Encoder}{Encoder.Region}. It models the image
read by a packer. In particular, the packing equivalence does not require
a proof that its argument came from a successful call to \code{rows}.
This choice makes it possible to substitute a third implementation
without changing the postcondition of any arithmetic routine.

Listing~\ref{lst:migration}
factors the public client through a packer supplied by the caller. A
packer can fail, so the required local equality includes failure. The
proof first substitutes a function equal on every memory image. What
remains is the scalar theorem with exactly its original hypotheses.
\begin{lstlisting}[basicstyle=\footnotesize\ttfamily,float=htbp,caption={Substitution at the packer interface (\texttt{MigrationClient.lean})},label={lst:migration}]
import MlKem.Object.Migration
open MlKem MlKem.PublicKey MlKem.Object

abbrev Packer := Encoder.Region $\to$ Option (List Octet)

def withPacker {k : Nat} (f : Packer) (c : Client.Context)
    (x : Inputs k) : Option (List Octet) := do
  let v $\leftarrow$ Client.rows c x
  f (Encoder.image (fun i : Fin k => v[i.val]) x.rho c.padding)

theorem reuse {k : Nat} (f : Packer)
    (eq : $\forall$ m, f m = Encoder.serialize k m)
    (c : Client.Context) (x : Inputs k) (v : Client.Valid c k)
    (lo : 2 $\le$ k) (hi : k $\le$ 4) :
    (withPacker f c x).map (List.map BitVec.toNat) =
      some (spec x) := by
  rw [show f = Encoder.serialize k from funext eq]
  exact Client.publicBytes_correct c x v lo hi

example (x : Inputs 3) :
    (SsePack.publicBytes Client.fixture x).map
      (List.map BitVec.toNat) = some (spec x) :=
  reuse (SsePack.serialize 3)
    (fun m => SsePack.serialize_eq m (by decide) (by decide))
    _ x (Client.fixture_valid (by decide)) (by decide) (by decide)
\end{lstlisting}
In the example, the type of \code{x} fixes rank three and
\src{Object/Client}{fixture_valid} supplies the local layout proof.
The argument \code{x} remains arbitrary. To use another linked loop,
one would implement its decoder and execution function and supply the
analogue of \code{serialize_eq}. A loop proved correct only for images
with canonical coefficients would require a weaker interface and an
extra invariant on the image supplied by the client.

\section{What equality of the public outputs establishes}\label{sec:iff}
For the compiler comparison one needs only equality of outputs on the
same input. An interoperability test often compares calls made with
different memory contexts and independently obtained data. When can it
establish equality at the row boundary?

\begin{theorem}[Public-format comparison]\label{thm:iff}
Fix $2\le k\le4$. Let $c,d$ be two valid contexts and let $x,y$ be
any post-sampling inputs of that rank. Write $U(x)$ for the family
of canonical public rows~\eqref{eq:key}. The scalar client's output
on $(c,x)$ equals the vector client's output on $(d,y)$ if and only if
\[
             U(x)=U(y) \quad\text{and}\quad \rho(x)=\rho(y).
\]
\end{theorem}
\begin{proof}
Theorem~\ref{thm:client} reduces both sides to successful results, so
failure of both programs cannot account for equality. Equality of the
lists of bytes is equivalent to equality of their lists of unsigned
values. Each row contributes exactly 384 values and each pair contributes
three. Splitting an equality of concatenations at these known lengths
gives equal suffixes and pairwise equality of the triples.
For a triple $(a,b,c)=D(x_0,y_0)$,
\[
 x_0=a+256(b\bmod 16),\qquad y_0=\lfloor b/16\rfloor+16c.
\]
The first nibble of $b$ holds $\lfloor x_0/256\rfloor$ because
$x_0<4096$. Thus the row entries agree at every even and odd index.
The converse follows by substitution into the format specification.
\end{proof}

The accompanying proof \code{MlKem.PublicFormat.compare_iff} uses a
generic lemma about \code{List.flatMap} with equal block lengths and
possibly different tails. It is applied once to the list of row numbers
and again to the 128 pair numbers. The code then uses vector
extensionality at a coefficient index $i$, recovering either the first
or the second coordinate of pair $\lfloor i/2\rfloor$.
\code{record_length} proves the specification length using
\src{PublicKey}{key_length}. The statement identifies only the
\emph{public result} of the row computation. It implies no uniqueness
of the inputs to~\eqref{eq:key}.

The distinction between Theorem~\ref{thm:iff} and
\code{serialize_eq} is essential. On arbitrary 16-bit words the
three-byte expression for $(4096,0)$ equals that for $(0,1)$, as also
checked by kernel reduction in the ancillary file. Both implementations
agree on those inputs. Only the canonical domain supports the stated
recovery argument.

\subsection{Using the public-format converse}
The published migration theorem compares the same call on two
implementations. The supplement \code{Serialization.lean} allows the
contexts to vary independently. In Listing~\ref{lst:format} we use
both directions, first changing both the context and the build, then
deducing equality of the public suffixes from an observed output equality.
\begin{lstlisting}[basicstyle=\footnotesize\ttfamily,float=htbp,caption={Comparing different memory contexts (\texttt{FormatClient.lean})},label={lst:format}]
import Serialization
open MlKem MlKem.PublicKey MlKem.Object MlKem.PublicFormat

theorem changeContext (c d : Client.Context) (x : Inputs 3)
    (hc : Client.Valid c 3) (hd : Client.Valid d 3) :
    Client.publicBytes c x = SsePack.publicBytes d x :=
  (compare_iff c d x x hc hd (by decide) (by decide)).mpr
    $\langle$rfl, rfl$\rangle$

theorem suffixMatch {x y : Inputs 3}
    (h : Client.publicBytes Client.fixture x =
         SsePack.publicBytes Client.fixture y) : x.rho = y.rho :=
  ((compare_iff _ _ x y (Client.fixture_valid (by decide))
    (Client.fixture_valid (by decide)) (by decide) (by decide)).mp h).2
\end{lstlisting}
The first proof needs two layout witnesses but no equality of padding
bytes. The second only inspects a component of the conclusion of
\code{compare_iff}. In both cases the per-build execution argument
stays inside the imported theorem.

\section{Evidence and scope}\label{sec:evidence}
\subsection{What is tied to a build}
The external readers locate selected functions and intervals in the
archive and public client. They compare instruction boundaries and bytes
with records exported from the Lean development. The Rust reader checks
relocations or linked targets at the selected references. For PC-relative
constants the comparison normalizes the four displacement bytes and
checks the actual referenced words separately. The linked reader decodes
from the start of each function, including when the selected setup
fragments and loop are separated. The model assumes intervening code
preserves the indicated setup values. The input and output regions for
packing are assumed accessible and disjoint.

\begin{table}[tb]
\centering\small
\caption{Replayed compiler comparison. Each column describes a separate
build. Archive and executable coverage overlap. Counts of instructions
are static and do not measure speed.}
\label{tab:builds}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Rust 1.94.0 & Rust 1.95.0\\
\midrule
Archive bytes / instructions &9,223 / 1,576&9,223 / 1,576\\
Packing iterations per row &64&32\\
Input / output bytes per iteration &8 / 6&16 / 12\\
Nine packing regions, bytes / instructions &815 / 197&1,341 / 285\\
Linked total, bytes / instructions &7,255 / 1,257&7,781 / 1,345\\
Linked conditional branches / calls &15 / 3&15 / 3\\
Linked data references / words &47 / 1,337&56 / 1,409\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:builds} reports both builds after local recompilation.
The executable includes five arithmetic intervals totaling 6,248 bytes
and 1,020 instructions. Here addition takes the place of the inverse
transform in the public client. The remaining checked executable bytes
come from packing, three suffix copies, and the forward and sign entry
and exit regions. The differences of 526 bytes and 88 instructions are
accounted for by the changed packing code. Nine new mask references
explain the additional 72 referenced words. Applying each build's
layout description to the other executable fails. The correspondence
checks therefore distinguish the builds even though~\eqref{eq:couple}
proves equivalence of the modeled behavior.

\subsection{Stage values and public records}
The differential suite reproduced 759 records. They consist of 588
transform calls, 136 multiply-accumulate and inner-product records,
34 products and a table record. The transform calls yielded
$588\cdot7\cdot256=1\,053\,696$ signed intermediate values per backend.
The portable and live AVX2 probes each agreed with their respective
models on these values. Intermediate snapshots are from the source
probes. The object result concerns completed arithmetic intervals,
allowing compiled code to interleave layers.

For the public-format comparison we used vector set 42 of the NIST
ACVP records~\cite{acvp}. The Rust clients receive the published test
seeds through the registry API. A separate Python driver obtains sampled
arrays for the Lean clients. Each public output is compared to the
published encapsulation key. Expected bytes are withheld from the
computations producing the outputs. Table~\ref{tab:key} gives the
counts for \emph{one} set of records, shared by the two builds and
the Lean models. All comparisons agreed.

\begin{table}[tb]
\centering\small
\caption{Public encapsulation-key bytes per implementation. The first
three rows each comprise 25 test cases.}
\label{tab:key}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Parameter set & Case IDs & Bytes per case & Rows & Bytes compared\\
\midrule
ML-KEM-512  &1--25&800&50&20,000\\
ML-KEM-768  &26--50&1,184&75&29,600\\
ML-KEM-1024 &51--75&1,568&100&39,200\\
\midrule
All &1--75&&225&88,800\\
\bottomrule
\end{tabular}
\end{table}

A smaller independent test in \code{anc/public_format.py} enumerates
all $3329^2=11\,082\,241$ canonical pairs. For each pair it compares
the arithmetic digits to the three-byte little-endian representation
of the shifted bitwise expression and checks the inverse digit equations.
It also reads the three complete public records for cases 1, 26 and 51
and compares both their rows and suffixes. On the separate
\code{changed-tail.json} control the rows still agree, but the comparison
reports byte 799, the last byte of the rank-two suffix. These checks
exercise the interpretation of the interface. The universal statement
is Theorem~\ref{thm:iff}.

\subsection{How much of the scalar proof does the vector client use?}
We measured syntactic dependencies in one compiled library that
contains both models. For each client theorem we followed references
to declarations in \code{MlKem.*} modules transitively, counting each
name once, including the root. The collector uses Lean's
\code{ConstantInfo.getUsedConstantsAsSet} on the type and value, with
its standard links for inductives, constructors and recursors.
Definitions can lead to further proofs. We counted theorems only
\emph{after} taking the closure. We include private and generated names
and assign each to the module recorded by the environment. Lean, its
standard library and the tactic package are outside this count.

\begin{table}[ht]
\centering
\caption{Reachable project declarations for the two
\code{publicBytes_correct} theorems. The last line counts the vector
closure after removing the scalar closure. A module can contribute
both shared and additional names.}
\label{tab:reuse}
\begin{tabular}{@{}lrrr@{}}
\toprule
Root or set & Modules & Declarations & Theorems\\
\midrule
Scalar client & 53 & 1,750 & 906\\
Vector client & 56 & 1,871 & 970\\
Common to both & 53 & 1,750 & 906\\
Vector only & 4 & 121 & 64\\
\bottomrule
\end{tabular}
\end{table}

The vector proof directly references two project theorems,
\code{SsePack.agrees} and the scalar \code{Client.publicBytes_correct}.
Consequently the entire scalar closure is shared
(Table~\ref{tab:reuse}). Of the 64 additional theorem names, 29 come
from \code{SseCode}, 27 from \code{SsePack}, six from \code{Migration}
and two from the existing \code{Encode12} module. The last two illustrate
why membership in the additional set does not imply newly written code.
This measure records which proofs the compiled result uses. It cannot
measure author time or the work required to extract new instructions.

\subsection{Proof replay}
The axiom audit enumerated 1,689 theorem declarations under \code{MlKem}
and 209 under \code{CryptoAutomation}, including generated helpers.
The suite invokes \code{leanchecker} on the library. Its separate
export checks the presence of 137 requested theorem records before
passing the dependency closure to Nanoda~\cite{nanoda}. The replay
reported 7,536 declarations with no errors. This count includes
dependencies and is not a count of project theorems. The permitted
axioms are \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The reports for \code{compare_iff} and \code{record_length} list the same three.

\subsection{Limits of the claim}
A checked computation on instruction records depends on the chosen
instruction semantics. The semantics model register roles, vector lanes,
local addressing and selected calls. They are restricted to the patterns
at hand. External extraction, object-file parsing, runtime dispatch,
the surrounding glue code, the loader and the behavior of the processor
are outside the proof. In particular, the fact that the selected
intervals occur in an executable does not show that a particular run
took them. The client result begins after sampling, with the inputs
to~\eqref{eq:key} and the suffix provided separately. The test set adds
interoperability evidence across that boundary. These are functional
correctness results for the specified arithmetic and public encoding.
They give no whole-KEM, timing or security guarantee.

\section{Related work}
\paragraph{Arithmetic and implementation verification.}
Hwang et al.~\cite{hwang} used CryptoLine to verify NTT-based multiplication
and range properties for Kyber and other implementations on AVX2 and
Cortex-M4. Almeida et al.~\cite{kyber,kyber24} developed a formal
specification and verified Kyber implementations using EasyCrypt and
Jasmin. Jazzline~\cite{jazz} addresses composition of CryptoLine
functional correctness proofs for Jasmin programs. These results make
both polynomial multiplication and vector arithmetic established targets
of mechanized verification.

\paragraph{Rust and object-level proofs.}
Bhargavan et al.~\cite{libcrux} describe the use of hax and F* for
libcrux's Rust ML-KEM code. Ho et al.~\cite{aeneas} apply Aeneas and
Lean to Rust cryptographic software, including ML-KEM in SymCrypt.
The source quotation in this library is narrower, specialized to two
pinned crate layouts. It is complemented by a proof over separate
object records. Haselwarter et al.~\cite{lastyard} address the
connection to machine code in foundational end-to-end verification.
The \texttt{mlkem-native} project~\cite{native} and the machine-code
work described by Becker, Harrison and Kocaogullar Sener~\cite{aws}
cover compiled arithmetic using HOL Light and include comparisons across
builds. Mazzucato et al.~\cite{relational} use relational Hoare logic
in HOL Light to prove equivalence between optimized assembly routines
and counterparts designed for verification. We specialize the relation
to one vector and two scalar iterations, then use equality of partial
functions to carry a client proof across RustCrypto builds. The
dependency counts in Table~\ref{tab:reuse} quantify precisely which
project declarations the new proof reuses. This lets us study the separation between a common coefficient result, a
changed packing loop and an independently checked relation on public
outputs. The external ELF checks remain a distinct trust boundary.

\section{Reproduction and conclusion}
Use \href{\githome/lean-ml-kem-ntt/tree/738b058da222fd13c5f7d97b96f6639873cb8931}{\texttt{lean-ml-kem-ntt}
at \texttt{738b058da}}, including its snapshot of
\href{\githome/lean-crypto-tactics/tree/80bd3902a5379a50b438d66328c0f3707ede5fdf}{\texttt{lean-crypto-tactics}
at \texttt{80bd3902a}}. The full run requires Linux x86-64, Lean 4.35.0,
\code{leanexport}, \code{nanoda_bin}, Python 3.10 or newer, GNU binutils
and the two Rust toolchains in Table~\ref{tab:builds}. Live vector
comparisons require AVX2. From the extracted paper, the command
\code{python3 -S anc/clients.py ROOT} checks both clients using the
checkout in \code{ROOT/lean-ml-kem-ntt}. With \code{A} the ancillary
directory, run
the following from the checkout.
\begin{lstlisting}
scripts/check.sh --all
lake env lean --trust=0 -DwarningAsError=true "$\$$A/Serialization.lean"
python3 -S "$\$$A/public_format.py" > public_format.json
diff "$\$$A/public_format.json" public_format.json
python3 -S "$\$$A/reuse.py" > reuse.json
diff "$\$$A/reuse.json" reuse.json
\end{lstlisting}
The repository's \code{--lean} option runs the proof replay without
the Rust comparisons. The smaller public-format test needs only the
checked-in examples and Python.

A compiler change can invalidate instruction correspondence while leaving
the relevant functional specification intact. The useful observation in
this case was the point at which the two loops have consumed the same
sources, emitted the same number of bytes and face the same exit decision.
Proving equality there permitted reuse of the arithmetic and client
theorems. Proving the converse on canonical rows clarifies exactly what
a public-byte comparison tests.
\section*{Acknowledgment}
A generative AI tool (AI) drafted the manuscript and assisted with
the literature review, supplementary Lean proofs, experiments and
typesetting.

\end{document}